\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,hyperref}
\hypersetup{hidelinks,
  pdftitle={An Infinite Additive-Square-Free Word on Six Integers of Diameter 93},
  pdfauthor={Chunqing Liu and Chuyu Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\Delta}

\newcommand{\Z}{\mathbb Z}
\title{An Infinite Additive-Square-Free Word\protect\\on Six Integers of Diameter 93}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct an infinite word on exactly the integers $\{0,1,10,14,31,93\}$
in which no two consecutive nonempty blocks of equal length have the same
sum. Its alphabet has diameter $93$; the diameter of Shallit's explicit
six-integer alphabet is approximately $2.32\times10^{80}$ times as large.
The construction encodes the fixed point of a $97$-uniform substitution
by blocks of length $735$. Its key step is to impose a modular separation
condition on each of two reflected prefix functions only where that
function can attain their minimum.
\end{abstract}

\noindent{\small\textit{Keywords:} additive squares, combinatorics on words,
integer alphabets, uniform substitutions.}

\section{The result}

Let $w=(w_i)_{i\geq0}$ be an integer word. An \emph{additive square}
is a pair of consecutive blocks of the same positive length and the
same sum. Write
\[
 P_w(n)=\sum_{0\leq i<n}w_i,\qquad
 \D_h P(i)=P(i)-2P(i+h)+P(i+2h).
\]
Thus $w$ is additive-square-free if and only if
$\D_h P_w(i)\ne0$ for every $i\geq0$ and every $h\geq1$.
The diameter of a finite alphabet $A\subset\Z$ is $\max A-\min A$.

\begin{theorem}\label{thm:main}
There exists an infinite additive-square-free word whose alphabet is
exactly
\[
 \{0,1,10,14,31,93\}.
\]
\end{theorem}

The theorem gives $D_6\leq93$, where $D_k$ is the least diameter
of an integer alphabet of size $k$ that occurs in full in an infinite
additive-square-free word. Translating each letter by $1$ gives the
positive alphabet $\{1,2,11,15,32,94\}$: both sums for blocks of
length $h$ increase by $h$.

Shallit's six-letter construction~\cite[Sec.~2, Eq.~(1)]{Shallit6}
has least letter $1$ and greatest letter $(H+2)U+1$, where
$H=2^{59}+1$ and $U=(2\cdot85^{11})^3+1$. Thus the ratio of
the diameters of the two explicit alphabets is
\[
  \frac{(H+2)U}{93}
  =\frac{(2^{59}+3)\bigl((2\cdot85^{11})^3+1\bigr)}{93}
  \approx 2.32\times10^{80}.
\]
This compares constructions, not lower bounds. The objective here
is a small diameter at fixed alphabet size, rather than a reduction
in the number of letters. Gabri\'c and Shallit~\cite{GS5} gave a
five-letter construction. For four letters, Liu and
Liu~\cite{LLFour} proved existence and asked for the least diameter;
their subsequent construction gives $D_4\leq9{,}946$~\cite{LL9946}.
We do not determine $D_6$.

The construction works as follows. A periodic pattern of length $49$ will force the
half-length of any additive square to be divisible by $49$. This
leaves a choice of a cut within that pattern. For each cut we need a
function $Q$ whose second differences never vanish. To move from one
cut to the next, we can increase $Q$ only by $0$, $1$ or $3$.
We construct these functions by taking the minimum of two expressions
which use consecutive prefix sums of an auxiliary word. The choice of
expression is visible modulo $3$. Once the three cuts in a second
difference agree on this choice, a second test modulo $6$ reduces the
problem to the auxiliary word.

\section{Two elementary observations}

For a finite word $A=(A_0,\ldots,A_{q-1})$ let $C_A$ denote the
prefix sum of its infinite periodic repetition. In particular,
\[
 C_A(qn+r)=n\sum_{s=0}^{q-1}A_s+\sum_{s<r}A_s
 \qquad(0\leq r\leq q).
\]
If the finite test
\begin{equation}\label{eq:periodic}
 \D_h C_A(i)\not\equiv0\pmod m
 \qquad(0\leq i<q,\quad 1\leq h<q)
\end{equation}
holds, then $\D_h C_A(i)\equiv0\pmod m$ implies $q\mid h$ for all
$i,h\geq0$. Indeed, increasing either $i$ or $h$ by $q$ adds an
arithmetic progression to the three values of $C_A$. In particular
the row sum must be included when the three cuts cross a period
boundary.

We will also use the following fact twice. If $x,y,z$ lie in at
most two residue classes modulo $3$ and $x-2y+z\equiv0\pmod3$, then
$x\equiv y\equiv z\pmod3$. In fact $x+y+z\equiv0\pmod3$, and two
of the three residues agree.

\section{The auxiliary word}\label{sec:source}

We give the construction of the auxiliary word for completeness.
Throughout, remainders are least nonnegative residues. Define
$F:\Z/97\Z\longrightarrow\{0,\ldots,11\}$ by $F(0)=0$ and
\[
 F(5^j\bmod97)=(1,2,4,5,7,8,10,11)_{j\bmod8}
 \qquad(0\leq j<96),
\]
with indices starting at zero. The $96$ indicated powers are distinct.
Set
\[
 G_r=\bigl(6+5(F(r+15)-F(r+14))\bigr)\bmod12
 \qquad(0\leq r<97).
\]
The arguments of $F$ are read modulo $97$. We have
$\sum_r G_r=510$, and $G$ passes~\eqref{eq:periodic} with $q=97$
and $m=12$. These are $97\cdot96=9{,}312$ tests. The short
verification in Appendix~\ref{app:check} also gives all the data
needed to reproduce the word.

Starting with $U_0=0$, put
\[
 v_r=\min\left(78,U_r+\left\lfloor\frac{26-G_r}{12}\right\rfloor\right),
 \qquad
 U_{r+1}=\begin{cases}
 v_r-1,&0<v_r<78\ \text{and}\ 3\mid v_r,\\
 v_r,&\text{otherwise}.
 \end{cases}
\]
Direct computation gives $U_{97}=78$. The recursion gives
\[
 0\leq 12(U_{r+1}-U_r)\leq 26-G_r,\qquad
 U_r\in\{0,78\}\ \text{or}\ 3\nmid U_r .
\]
For $0\leq x\leq26$, define a word $\phi(x)$ of length $97$ by
\begin{equation}\label{eq:phi}
 \phi(x)_r=G_r+12\bigl(\min(U_{r+1},3x)-\min(U_r,3x)\bigr).
\end{equation}
Every letter of $\phi(x)$ lies in $[0,26]$. As $\phi(15)_0=15$,
the words $\phi^j(15)$ are nested prefixes of an infinite fixed
point $a=(a_n)_{n\geq0}$. We write $P=P_a$.

\begin{proposition}\label{prop:source}
The word $a$ is additive-square-free.
\end{proposition}
\begin{proof}
Each row $\phi(x)$ has sum $510+36x$. Telescoping~\eqref{eq:phi}
gives
\begin{equation}\label{eq:source}
 P(97n+r)=510n+36P(n)+C_G(r)+12\min(U_r,3a_n)
 \qquad(0\leq r\leq97).
\end{equation}
In particular $P(i)\equiv C_G(i)\pmod{12}$.

Suppose that $\D_hP(i)=0$ for some $i\geq0$ and $h\geq1$, and
choose the least such $h$. By~\eqref{eq:periodic} for $G$ we have
$h=97d$ for some $d\geq1$. Write $i=97n+r$ with $0\leq r<97$.
Applying~\eqref{eq:source} at the three cuts and dividing by $12$
gives
\[
 3\D_dP(n)+\min(U_r,3a_n)-2\min(U_r,3a_{n+d})
                  +\min(U_r,3a_{n+2d})=0.
\]
If $U_r=0$ the three minimum terms vanish. If $U_r=78$ they all
choose the variable term. Otherwise the two choices have distinct
residues modulo $3$, so the three minima must again make the same
choice. We obtain either $\D_dP(n)=0$ or $\D_dP(n+1)=0$, using
$P(n+1)=P(n)+a_n$ in the second case. Both contradict $0<d<h$.
\end{proof}

\section{Two reflected paths}\label{sec:paths}

We now construct $18$ functions $Q_0,\ldots,Q_{17}$ on the
nonnegative integers. Each will have no zero second difference at
a positive step. We require
\begin{equation}\label{eq:requirements}
 Q_{17}(q)=Q_0(q+1),\qquad
 Q_{t+1}(q)-Q_t(q)\in\{0,1,3\}\quad(0\leq t<17).
\end{equation}

Let
\[
 S=\{9,10,26,41,42,74,89,90,96,105,106,122,137,138,170,185,186,202\}.
\]
For $0\leq j\leq240$ define
\begin{equation}\label{eq:paths}
 Z_j=\#\{s\in S:s\leq j\},\qquad H_j=j-Z_j,\qquad L_j=42-Z_{240-j}.
\end{equation}
Write $q=15n+b$, $0\leq b<15$. For $0\leq t\leq16$ put $j=16b+t$
and define
\begin{equation}\label{eq:middle}
 Q_t(q)=18P(n)+141n+b+\min\{3H_j,\ 18a_n+1+3L_j\}.
\end{equation}
Finally set $Q_{17}(q)=Q_0(q+1)$. Note that $Q_0(0)=0$.

\begin{lemma}\label{lem:steps}
The functions in~\eqref{eq:middle} satisfy~\eqref{eq:requirements}.
Moreover, the first term of the minimum can be chosen only for
$j\leq213$, and the second only for $j\geq27$.
\end{lemma}
\begin{proof}
Both $H$ and $L$ have increments in $\{0,1\}$. For $0\leq j<240$,
$H$ stays constant precisely when $j+1\in S$, while $L$ increases
precisely when $240-j\in S$. No two elements of $S$ sum to $241$.
Hence whenever $L$ increases, so does $H$. The difference $g=H-L$
therefore has increments in $\{0,1\}$. The values at the two ends of
the overlap are
\[
 (g_{26},g_{27})=(-1,0),\qquad
 (g_{213},g_{214})=(156,157).
\]
The first term of the minimum is chosen precisely when $g_j\leq6a_n$.
Since $0\leq6a_n\leq156$, the stated restrictions on $j$ follow.

For $t<16$, if the choice stays the same the minimum increases by
$0$ or $3$. A change of choice occurs only when $g$ goes from $6a_n$
to $6a_n+1$. In this case $H$ increases and $L$ stays constant, so
the minimum increases by $1$.

For the last step, when $b<14$, the pairs $(b,16)$ and $(b+1,0)$
give the same $j$, so $Q_{17}(q)-Q_{16}(q)=1$. When $b=14$,
we have $j=240$ at $t=16$, and $L_{240}=42$. Consequently
\begin{align*}
 Q_{16}(15n+14)
 &=18P(n)+141n+14+18a_n+1+3\cdot42\\
 &=18P(n+1)+141(n+1)=Q_0(15n+15).
\end{align*}
This gives the remaining increment $0$.
\end{proof}

The restrictions on $j$ in Lemma~\ref{lem:steps} are important.
For example, $t=9$, $b=11$ and $h=1$ give the three indices
$185,201,217$ in the next lemma. The second difference of $H$ there
is $169-2\cdot184+199=0$, but the first term cannot be chosen at $217$.

\begin{lemma}\label{lem:phase}
Fix $0\leq t\leq16$, $0\leq b<15$, $1\leq h<15$ and write
\[
 j_u=16\bigl((b+uh)\bmod15\bigr)+t\qquad (u=0,1,2).
\]
Then
\begin{align}
 \max_u j_u\leq213 &\implies H_{j_0}-2H_{j_1}+H_{j_2}
                             \not\equiv0\pmod6,\label{eq:high}\\
 \min_u j_u\geq27 &\implies L_{j_0}-2L_{j_1}+L_{j_2}
                             \not\equiv0\pmod6.\label{eq:low}
\end{align}
\end{lemma}
\begin{proof}
Since $16\cdot15=240$ is divisible by $6$, we have
$j_0-2j_1+j_2\equiv0\pmod6$. Thus~\eqref{eq:high} is the test for
a nonzero second difference of $Z$ on the same three indices.
Also
\[
 240-(16b+t)=16(14-b)+(16-t).
\]
Reflection replaces $h$ by $15-h$ and takes the domain in
\eqref{eq:low} to the domain in~\eqref{eq:high}. It follows
from~\eqref{eq:paths} that it suffices to test $Z$ on the latter
domain.

For a fixed $t$, form the list of $Z_{16b+t}\bmod6$ in increasing
order of $b$ subject to $16b+t\leq213$. The following table gives
three such lists, with one digit per entry. The last six columns
count second differences of each residue. For each starting index
$b$ in a list and each $1\leq h<15$, take the three indices
$b,b+h,b+2h$ modulo $15$ and count the triple only if all three
indices are present in the list.
\begin{center}
\begin{tabular}{rc*{6}{r}}
\toprule
$t$ & List & $0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
$0$  & \texttt{02355035022350} & 0 & 28 & 24 & 26 & 52 & 38\\
$9$  & \texttt{1245514512245}  & 0 & 16 & 30 & 18 & 30 & 38\\
$10$ & \texttt{2355025022350}  & 0 & 38 & 10 & 24 & 50 & 10\\
\bottomrule
\end{tabular}
\end{center}
For $0\leq t\leq5$ the list is the first row. For $6\leq t\leq8$
it is the first row with its last entry deleted. For
$10\leq t\leq15$ it is the third row. At $t=16$ it is the first
row with its initial entry deleted, which translates the indices
by one. Thus the $168+132+132=432$ tests in the table suffice.
Checking all $t$ directly gives $2{,}460$ triples for each of
\eqref{eq:high} and~\eqref{eq:low}.
\end{proof}

\begin{proposition}\label{prop:middle}
For $0\leq t\leq17$, $q\geq0$ and $d\geq1$ we have
$\D_d Q_t(q)\ne0$.
\end{proposition}
\begin{proof}
Fix $t\leq16$ and suppose $\D_d Q_t(q)=0$. Since $141n+b=q+126n$,
the residue of $Q_t(q)-q$ modulo $3$ is $0$ for the first choice
in~\eqref{eq:middle} and $1$ for the second. The three arguments
$q,q+d,q+2d$ must therefore make the same choice. With $\epsilon$
the common residue, we have at each argument
\begin{equation}\label{eq:split}
 \frac{Q_t(q)-q-\epsilon}{3}
 =42n+6P(n+\epsilon)+
 \begin{cases}
 H_j,&\epsilon=0,\\
 L_j,&\epsilon=1.
 \end{cases}
\end{equation}
The second difference of the left side is zero. The first two
terms on the right are multiples of $6$. If $15\nmid d$, apply
Lemma~\ref{lem:phase} with $h=d\bmod15$. Lemma~\ref{lem:steps}
ensures that the relevant domain condition holds at all three
arguments, so we obtain a contradiction.

Thus $d=15e$ with $e\geq1$. The three values of $b$, and hence
of $j$, now coincide. Taking the second difference
of~\eqref{eq:split} gives $6\D_e P(n+\epsilon)=0$, contrary to
Proposition~\ref{prop:source}. Finally,
$\D_d Q_{17}(q)=\D_d Q_0(q+1)\ne0$.
\end{proof}

\section{The six letters}

Obtain $B$ from the following string by replacing $0,1,2,3$ by
$0,1,10,14$, respectively.
\begin{center}
\texttt{0201020301303201020302101312021230323010201312023}
\end{center}
It has length $49$, contains $17$ zeros and has sum $270$. It
passes~\eqref{eq:periodic} with $q=49$ and $m=31$, a total of
$49\cdot48=2{,}352$ tests. Put
\[
 T_r=\#\{s:0\leq s<r,\ B_s=0\}\qquad(0\leq r\leq49).
\]
Define a function $X$ by
\begin{equation}\label{eq:final}
 X(49q+r)=C_B(49q+r)+31Q_{T_r}(q)
 \qquad (0\leq r\leq49).
\end{equation}
The two descriptions at a boundary agree because $T_{49}=17$,
$T_0=0$ and $Q_{17}(q)=Q_0(q+1)$. Also $X(0)=0$. Define
$w_i=X(i+1)-X(i)$, so $X=P_w$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
When $B_r\ne0$ we have $w_{49q+r}=B_r$. At each zero of $B$ the
letter is $31(Q_{T_r+1}(q)-Q_{T_r}(q))$, which belongs to
$\{0,31,93\}$ by Lemma~\ref{lem:steps}. All six values already
occur in the first $49$ letters.
\begin{center}
\begin{tabular}{l*{6}{r}}
\toprule
Letter & $0$ & $1$ & $10$ & $14$ & $31$ & $93$\\
One zero-based position & $18$ & $3$ & $1$ & $7$ & $46$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Suppose that $\D_h X(i)=0$ for some $h>0$. Reducing~\eqref{eq:final}
modulo $31$ and using~\eqref{eq:periodic} for $B$ gives $49\mid h$.
Write $h=49d$ and $i=49q+r$ with $0\leq r<49$. The three cuts have
the same $r$, and $\D_h C_B(i)=0$ by periodicity of the letters.
Hence $31\D_d Q_{T_r}(q)=0$, contradicting
Proposition~\ref{prop:middle}.
\end{proof}

The $15$ successive copies of the pattern starting at $q=15n$
depend only on $a_n$ after the zeros are filled. Indeed the terms
involving $P(n)$ and $n$ cancel in the increments, including at the
last boundary by Lemma~\ref{lem:steps}. Thus the encoding is
$15\cdot49=735$-uniform. Its row on a letter $x$ has sum
$15\cdot270+31(141+18x)=8421+558x$.

\section{Verification}

The proof uses finite tests of residues and individual substitution
rows. No bound on the positions or lengths of additive squares
enters the argument. The passage to arbitrary lengths follows from
the descent in Proposition~\ref{prop:source} and the two divisibility
arguments above.

Theorem~\ref{thm:main} has also been checked by the Lean 4.36.0
kernel. The four source modules are \texttt{Source97Core},
\texttt{D93InnerCore}, \texttt{D93Inner} and \texttt{D93}.
The final declarations \texttt{exact\_alphabet} and
\texttt{all\_lengths}, in the namespace \texttt{SixIntegers.D93},
establish the exact alphabet
and avoidance at every starting position and every positive
half-length for the same explicitly defined word.
Their reported axioms are only \texttt{propext} and \texttt{Quot.sound}.
The development uses the bundled standard library and
\texttt{Lean.Elab.Tactic.Omega}, without Mathlib.

\paragraph{AI use.}
The authors used ChatGPT for mathematical exploration, programming
and preparation of the manuscript.

\paragraph{License.}
This manuscript is licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International license (CC BY 4.0)}.

\appendix
\section{Finite verification}\label{app:check}

The following Python code reproduces all parameters and checks the
finite assertions. Run the two parts together with assertions enabled.
The first part checks the $96$ powers of $5$, the $97$ threshold
updates, all $27$ source rows with their $98$ prefix sums, and the
$9{,}312+2{,}352$ periodic tests. It retains the sums across period
boundaries by forming three copies of each word.
{\small
\begin{verbatim}
from itertools import accumulate

def periodic(A, m):
    q = len(A)
    C = list(accumulate(A * 3, initial=0))
    for i in range(q):
        for h in range(1, q):
            assert (C[i] - 2*C[i+h] + C[i+2*h]) % m
    return q*(q-1)

F = [0]*97
for i in range(96):
    r = pow(5, i, 97)
    assert r and F[r] == 0
    F[r] = (1,2,4,5,7,8,10,11)[i % 8]
G = [(6 + 5*(F[(i+15)%97] - F[(i+14)%97])) % 12
     for i in range(97)]
assert sum(G) == 510 and periodic(G, 12) == 9312
U = [0]
for g in G:
    v = min(78, U[-1] + (26-g)//12)
    if 0 < v < 78 and v % 3 == 0:
        v -= 1
    assert 0 <= 12*(v-U[-1]) <= 26-g
    U.append(v)
assert U[-1] == 78
assert all(v in (0,78) or v % 3 for v in U)
for x in range(27):
    D = [12*min(u,3*x) for u in U]
    A = [g+D[i+1]-D[i] for i,g in enumerate(G)]
    assert min(A) >= 0 and max(A) <= 26
    assert x != 15 or A[0] == 15
    assert list(accumulate(A, initial=0)) == [
        v+D[i] for i,v in enumerate(accumulate(G, initial=0))]
    assert sum(A) == 510+36*x

ring = "0201020301303201020302101312021230323010201312023"
B = [(0,1,10,14)[int(c)] for c in ring]
assert len(B) == 49 and B.count(0) == 17 and sum(B) == 270
assert periodic(B, 31) == 2352
\end{verbatim}
}

The second part checks the $240$ increments of $g$ and the two sets
of $2{,}460$ triples. It prints the three rows of the residue table
and checks all
$27\cdot15\cdot17=6{,}885$ encoding increments, and the six
occurrence witnesses. The final line uses zero-based positions.
{\small
\begin{verbatim}
S = (9,10,26,41,42,74,89,90,96,105,106,122,137,138,
     170,185,186,202)
assert all(241-s not in S for s in S)
Z = [sum(s <= j for s in S) for j in range(241)]
H = [j-Z[j] for j in range(241)]
L = [42-Z[240-j] for j in range(241)]
g = [h-l for h,l in zip(H,L)]
assert all(g[j+1]-g[j] in (0,1) for j in range(240))
assert (g[26],g[27],g[213],g[214]) == (-1,0,156,157)
assert (H[185],H[201],H[217]) == (169,184,199)
counts = [0,0]
for t in range(17):
    freq = [0]*6
    for b in range(15):
        for h in range(1,15):
            i,j,k = [16*((b+u*h)%15)+t for u in range(3)]
            if max(i,j,k) <= 213:
                assert (H[i]-2*H[j]+H[k]) % 6
                counts[0] += 1
                freq[(Z[i]-2*Z[j]+Z[k]) % 6] += 1
            if min(i,j,k) >= 27:
                assert (L[i]-2*L[j]+L[k]) % 6
                counts[1] += 1
    if t in (0,9,10):
        print(t, [Z[i]%6 for i in range(t,214,16)], freq)
assert counts == [2460,2460]

def f(x,b,t):
    j = 16*b+t
    return b + min(3*H[j], 18*x+1+3*L[j])

def steps(x,b):
    a = [f(x,b,t) for t in range(17)]
    a.append(f(x,b+1,0) if b < 14 else 141+18*x)
    return [v-u for u,v in zip(a,a[1:])]

for x in range(27):
    assert f(x,0,0) == 0
    for b in range(15):
        e = steps(x,b)
        assert set(e) <= {0,1,3} and e[-1] == int(b < 14)
it = iter(steps(15,0))
W = [z if z else 31*next(it) for z in B]
assert [W.index(z) for z in (0,1,10,14,31,93)] == [18,3,1,7,46,0]
\end{verbatim}
}
\end{document}